\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=.9in]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\PaperTitle{Two strict local maxima at the second stability switch for symmetric decagons}
\PaperAuthors{Robert Barritz}\PaperPublicVersion{1}\PaperEditionDate{29 November 2026}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\GL}{\mathrm{GL}_2(\mathbb R)}
\begin{document}\PaperTitleBlock
\begin{abstract}
At a specified distance from the affine-regular hexagon, two inequivalent symmetric decagons tie for greatest displacement on a contact arc. We show, by a computer-assisted argument, that each is a strict local maximum among all symmetric decagons at the same distance and centering gap, modulo linear equivalence. The proof follows an actual minimizing enclosing quadrilateral as its four supporting normals move. A finite certificate bounds the displacement in each incident polar chart. Uniqueness of the minimizing enclosure at the tied bodies and compactness place every nearby feasible body in the scope of this bound.
\end{abstract}
\PaperAssuranceStatus{These results are provisional. AI reviewers reconstructed the candidate proof and the first manuscript revision and replayed their finite checks. The proof depends on the enclosure reductions and interval calculations described below. Qualified unbriefed human mathematical examination and formal verification are undocumented.}

\section{The local question}
For a centrally symmetric planar convex body $K$ centered at zero let $\|x\|_K$ denote its gauge. The vertex index $V(K)$ is the infimum of the sums of the gauges of the vertices of enclosing polygons \cite{bl}. For $W(K)$ take the infimum over centered enclosing parallelograms. Write $G=W-V$. We measure distance by
\[
 d(K,L)=\inf\{\alpha: K\subset A L\subset \alpha K,\ A\in\GL\}.
\]
Write $H=\{(x,y):|x|,|y|,|y-x|\le1\}$ and fix $h=1/128$. Let $B$ be the stationary four-contact reference selected by \cite[\S2]{arc}. On the contact arc of that paper the normalized deficit is $\tau=(G(B)-G(K))/h^6$. At its second switch the decreasing-radius split body $P$ and increasing-radius split body $S$ tie in distance to $B$. Write $\tau_0$ for the unique $P$--$S$ switch root in
\[
 (0.26404547668141384500,\ 0.26404547668141384502),
 \qquad g_0=G(B)-\tau_0h^6 .
\]
The equations defining the root include equality of the two distances and stationarity on the arc. The published bracket identifies the switch. The certificates use input balls with radii below $5.45\cdot10^{-55}$ containing the joint root, independently re-isolated at 600 bits in a box of radius $10^{-100}$. The lifted interval tests add the stated coordinate cube to ball enclosures of the exact base lifts.

\begin{theorem}\label{thm}For each $X\in\{P,S\}$ there exists $\epsilon_X>0$ with the following property. If $K=-K$ has exactly ten extreme points and
\[
 d(K,X)<1+\epsilon_X,\qquad d(K,H)=1+h,\qquad G(K)=g_0,
\]
then $d(K,B)\le d(X,B)$. Equality holds precisely for the linear images of $X$.\end{theorem}

The restriction to the contact arc in \cite[Thm.~1.1]{arc} allowed the gap to be evaluated on specific enclosure branches. Leaving the arc can change the minimizing enclosure. We therefore keep an actual minimizing quadrilateral, its corner prices and a separate witness to the distance from $H$. Section~\ref{sec:entry} explains why one can choose these variables close to their baseline values. In the resulting coordinates, opening any constraint incurs a first-order loss; movement along the common zero set incurs a second-order loss. Together these bounds handle coupled variations.

\section{Base bodies and enclosure comparisons}
Use body coordinates $(\Gamma,s,p,g,\eta,\zeta)$ and write
\begin{align*}
 u&=1+p-hp/s,& v&=\Gamma hu/(1+\Gamma p),\\
 E&=(1+h,v),& U&=(p,u),\\
 C&=(1-h^2/(1-v)+\eta,\,1+h),&
 J&=(-s,1+h-s)+\zeta U,\\
 w&=-E+gh(E+\Gamma U).
\end{align*}
The ordered half-list is $(E,C,U,J,w)$; append its negatives. On the arc $\eta=\zeta=0$ and $k=g-(1+h+\Gamma p)^{-1}$. In the $(E,U)$ frame write $C=(A,\xi)$, $J=(x,y)$. With $Z$ the radius parameter of \cite[\S2]{arc}, the defining contacts are
\begin{equation}\label{arc}
 (Z-1)(\Gamma A-\xi)=\Gamma,\quad
 (yA-x\xi)[1+(A-\xi)(Z-1)]=yAZ,\quad W_d=W_a .
\end{equation}
Here $W_d,W_a$ are the two feasible centered costs of \cite[\S2]{arc}, each evaluated at its own optimizing radius. $B$ has $k=0$ and stationary gap on the zero-release curve. The two split roots ($k>0$) are interior stationary points on one connected equal-budget arc, on opposite sides of the radius of $B$. A minimum lies between the two strict maxima. The arc comparison identifies the maximizers and allows other stationary points or alignment kinks. Their respective $Z$ coordinates are approximately $2.431126809$ and $2.431126852$.

We use the following finite geometric comparisons. The companion report maps each to its implementation. In body-coordinate boxes of radius $10^{-13}$ about either root, the two centered trials remain feasible with their intended prices. In particular $W\le W_d,W_a$. At the roots the certified centered comparison gives equality. Define $1+f$ as the factor of the alignment with $B$ obtained by solving the five active rows of \cite[\S3]{arc}. With the active rows tied, the all-row check certifies that every inactive forward and reverse row is strictly dominated on the $10^{-13}$ boxes used in the alignment calculation, with the off-arc body variables $\eta,\zeta$ free. Thus this factor is a smooth feasible upper bound. The all-map comparison identifies it with the true distance throughout these boxes, in particular on the local stationary arc. The row bases in the implementation's numbering are $(2,7,11,16,19)$ for $P$ and $(2,7,11,15,18)$ for $S$. Only feasibility nearby and optimality at $X$ are needed. The optimal witnesses $H\subset MX\subset(1+h)H$ at either baseline are the symmetries of $H$, by the separate absolute-distance contact test of \cite[\S3]{arc} applied at the enclosed roots.

\paragraph{All equality cases for the unrestricted cost.}
Write $N_0,\ldots,N_9$ for the outward facet normals of $K$, scaled to support value one and numbered in cyclic half-list order starting with the edge $EC$. Tangent normals run around the polar polygon with the integer positions at its vertices. At $X$ the designated minimizing quadrilateral $Q_X$ has normal positions $(t_X,5,6,9)$ with $1<t_X<2$ ($t_X\simeq1.30768$ for both bodies). The only minimizing tangent quadrilaterals are $Q_X$ and $-Q_X$, up to cyclic labelling. We spell out the certificate interpretation because a lower bound permitting an unclassified equality case would be insufficient below.

The angular search takes as threshold an \emph{upper} enclosure of the designated cost. Its interval lower-bound comparisons prune strictly above that threshold. A discarded large corner also forces a strict loss since each other gauge is at least one. Strict monotonicity or descent on an angular cell excludes a minimum in the direction tested; a possible minimum at a polar knot must still be treated on the face. Shared box faces are covered, and a collision of ordered sides yielding a degenerate enclosing list is excluded by the cardinality bound below. On a common polar edge the price is one for a positively ordered pair, whose tangent lines meet at the corresponding primal vertex. The common-knot boundary uses the limiting price and the coincidence case is handled by the ordering and cardinality tests. For a determinant interval with nonpositive upper endpoint no positively oriented corner is possible. For a positive upper endpoint with lower endpoint at most $10^{-13}$, the search keeps a lower price bound and disables the derivative test. Gaps larger than five edges violate the orientation condition; simultaneous negation reduces equivalent index tuples. On a shared closed box face, any price piece attaining the maximum there remains in the derivative enclosure on both sides. Opposite strict cuts in the same coordinate cannot hide a minimum on that face. The only accepted patches surround cyclic or antipodal copies of the designated normal list. Their coordinate radii are at most $2\cdot10^{-7}$. On the enclosing cusp boxes of radius $2.01\cdot10^{-7}$ the cost majorizes a surrogate that agrees at the center. All sixteen orthants have strictly positive outward partials of this surrogate (lower bounds $1.71\cdot10^{-5}$ for each body). Integration outwards gives strict increase away from the center. With zero unresolved boxes, strict pruning and the cusp comparison together exclude another tangent minimizer. This uses the finite polar-cover and cusp reductions of \cite[\S3.1]{arc}, with switch-root inputs.

\section{Entry of every nearby feasible decagon}\label{sec:entry}
\begin{lemma}\label{entry}Fix $X=P$ or $S$. Given any sufficiently small tolerance in the variables below, every feasible decagon sufficiently close to $X$ has a representative in the six body coordinates, a hexagon witness near the identity, and an actual minimizing quadrilateral with corner prices and polar coordinates within that tolerance of a baseline lift.\end{lemma}
\begin{proof}
Suppose there is a contrary sequence $d(K_n,X)\to1$. Choose linear images between $X$ and $(1+o(1))X$. For each vertex of $X$, the sum $\phi_i$ of its two incident supporting normals, each normalized to support value one, satisfies $\phi_i\cdot v_i=2>\phi_i\cdot v_j$ for $j\ne i$. A vertex maximizing this functional on the image has value at least its value at the exposed vertex. By compactness and unique exposure such vertices converge to that vertex of $X$. Ten disjoint caps therefore contain one vertex each, since the images have exactly ten extreme points. This gives convergent cyclic half-lists. Appending the four entries of a change of frame near $I$ to the six body variables gives a map to the ten half-list coordinates. Its Jacobian determinant at either baseline is enclosed near $-5.60145\cdot10^{-5}$, away from zero. The inverse function theorem gives body representatives converging in the displayed chart.

Choose attained witnesses $H\subset M_nK_n\subset(1+h)H$ in these representatives. Common inner and outer Euclidean radii bound the maps and their inverses. A subsequential limit witnesses the optimal factor at $X$ and hence is a hexagon symmetry by the baseline uniqueness certificate (step 9 of the full replay, using \path{hex_metric.py}). Composing with its inverse on the target gives $M_n\to I$. In particular the signed side tests below are applied with $\det M_n>0$.

A multiplicative sandwich implies continuity of both indices: for $K\subset L\subset aK$ an enclosure of $L$ also encloses $K$ at most a factor $a$ more expensively, and dilation by $a$ converts an enclosure of $K$ to one of $L$ with the same cost bound. This argument also applies at fixed cardinality. The hexagon lower bounds for three and five vertices are respectively $5.918774$ and $5.969230$ \cite[\S3.1]{arc}; division by $1+h$ still gives strict separation from $V(X)<5.815$. Six or more vertices cost at least six. Consequently the unrestricted infimum nearby is approached by four-vertex lists. Bounded gauge sums give compact vertex lists. In a limit these still enclose the body; collapse to a triangle leaves an extra boundary point with limiting gauge at least one and costs at least $V_3(K)+1>6$. Thus a genuine minimizing quadrilateral exists. The supporting-side reduction of \cite[\S3.1]{arc} gives a tangent representative: at a slack side one may shorten an endpoint along its other supporting side toward contact, or toward the origin if both sides are slack. The supporting-side move preserves enclosure for sufficiently small movement, and convexity interpolates the endpoint gauge toward the contact gauge one. Continue each slide until the adjacent slack side first supports $K$. A vertex incident to two slack sides can first be moved radially until a side supports. The moves keep all old supporting sides, do not increase the cost and add at least one supporting side at each completed step. A collapse to a triangle is excluded by the same cost bound. After finitely many steps the quadrilateral is tangent.

Apply the same compactness argument to tangent minimizers for $K_n$. Every subsequential limit obtained is minimizing at $X$ by continuity. Tangency passes to the limit by convergence of support values; the limiting vertices form a nondegenerate quadrilateral. The equality classification above allows cyclic relabelling and, if necessary, negation. Its normals then approach $(t_X,5,6,9)$. The first stays on the interior of the polar edge $N_1N_2$; each of the three knot normals can move onto either incident edge. These eight charts include their shared faces. Pass to a further subsequence to fix the chart. Corner gauges converge by continuity, as does the centered loss $\ell=W_d-W$ to zero. We have produced a compatible lift within any prescribed tolerance, contrary to the choice of the sequence. Only one lift per body is needed.
\end{proof}

\section{A necessary system for the actual gap}
In one of the eight charts write $M=I+T$ and let $u_0=N_1+(t-1)(N_2-N_1)$. For $i=1,2,3$ use
\[
 u_i=N_{k_i}+a_i(N_{k_i+\sigma_i}-N_{k_i}),\quad
 (k_1,k_2,k_3)=(5,6,9),\quad \sigma_i\in\{-1,1\}.
\]
Let $q_i$ be the intersection of consecutive lines $u_i\cdot q=u_{i+1}\cdot q=1$ with cyclic indices. Choose prices $b_i=\|q_i\|_K$ for an actual minimizing enclosure. In order, the 19 variables $Y$ are the six body coordinates, the four entries of $T$, then $t,a_1,a_2,a_3,b_0,b_1,b_2,b_3,\ell$. Write $[a,b,q]=\det(b-a,q-a)$. Define the following slacks in zero-based order:
\begin{align*}
 c_0,c_1,c_2:\quad&
 1+h-(ME)_x,\quad 1+h-(MC)_y,\quad 1+h-(MJ)_y+(MJ)_x;\\
 c_3,c_4,c_5:\quad&
 [-Mw,ME,e_1],\quad[ME,MC,(1,1)],\quad[MU,MJ,e_2];\\
 c_6,\ldots,c_{10}:\quad&
 W_a-W_d+\ell,\quad\ell,\quad a_1,\quad a_2,\quad a_3 .
\end{align*}
For rows 11 through 17, list $b_i-N_j\cdot q_i$ using respectively $j\in(2,3),(5,6),(7),(0,1)$ for $i=0,1,2,3$. Finally set
\[
 c_{18}=W_d-\ell-\sum_{i=0}^3 b_i-g_0 .
\]
For the lift of Lemma~\ref{entry}, all slacks are nonnegative. The first six follow from the sandwich with its orientation-preserving witness. The next two use feasibility of both centered trials. The corner rows follow from the definition of gauge. Row 18 is exactly zero since its value is $W(K)-V(K)-g_0$. Thus a change in the true minimizing enclosure or an additional cheap centered orientation cannot invalidate the system. At the baseline all rows vanish.

\section{The loss inequality and equality}
On $a_1=a_2=0$ the corner $q_1=-C$ has equal prices on facets 5 and 6. Rows 13 and 14 then coincide. Retain all rows except 14 as coordinates and compensate for the omitted row in the objective. The two rows can separate when the adjacent normals move. If the dropped row is omitted also from the objective, the multiplier of $a_2$ becomes negative in the four charts with $\sigma_2=+1$, for both bodies. Keep its effect by using the following decimal-rational weights $z\ge15000$, indexed by $(\sigma_1,\sigma_2)$ and valid for either $\sigma_3$:
\begin{center}
\begin{tabular}{@{}crr@{}}\toprule
 Signs & $P$ & $S$\\\midrule
 $(-,-)$ & $15346.813524390$ & $15420.752856730$\\
 $(-,+)$ & $30690.415300684$ & $30838.273648611$\\
 $(+,-)$ & $30634.268778636$ & $30781.853635691$\\
 $(+,+)$ & $45977.870554930$ & $46199.374427572$\\\bottomrule
\end{tabular}
\end{center}
Put
\[
 \widehat f=f+zc_{14},\qquad {\cal C}(Y)=((c_i)_{i\ne14},t).
\]
For feasible lifts $f\le\widehat f$; at the baseline the two agree. Write $J_c=D{\cal C}$. The interval tests on the full cube $\|Y-Y_X\|_\infty\le R=10^{-19}$ enclose
\begin{equation}\label{cert}
 \lambda=-J_c^{-T}\nabla\widehat f,\qquad v_t=J_c^{-1}e_{19},
 \qquad
 v_t^T\left(\nabla^2\widehat f+\sum_j\lambda_j\nabla^2{\cal C}_j\right)v_t .
\end{equation}
In all sixteen shape/chart cases the first eighteen entries of $\lambda$ exceed $0.96$ and the last expression is less than $-300000$. The last expression follows by differentiating the inverse-coordinate identities twice with the slacks held fixed. Adjacent normal determinants exceed $0.9059$. The chosen weights and interval arithmetic are specified in the companion report and the attached replay.

\paragraph{Domain of integration.}
For the fixed approximate inverse $A_0$ the checks give $q=\sup\|I-A_0J_c\|_\infty<1.9\cdot10^{-9}$ and $\|A_0\|_\infty<4.1\cdot10^7$. Set $\delta=(1-q)R/(2\|A_0\|_\infty)$. For any target within $\delta$ of ${\cal C}(Y_X)$, the map $Y\mapsto Y-A_0({\cal C}(Y)-\mathrm{target})$ is a contraction of the closed $R$-cube into itself. This gives an inverse on the whole target cube. The computed lower bound for $\delta/(2\sup\|J_c\|_\infty)$ exceeds $5\cdot10^{-29}$ in every chart. Starting in that smaller lifted cube, straight segments in target coordinates to zero slacks and then to $t_X$ stay in the domain of the inverse. The full-cube derivative bounds apply even if intermediate points do not represent feasible enclosures.

\paragraph{Exact stationarity on the zero-slack curve.}
The six zero sandwich rows have solution $\eta=\zeta=T=0$ for each nearby $(\Gamma,s,p,g)$. These rows depend on neither the angular variables nor the prices and centered loss. Their derivatives in the other four body variables vanish by the structural identities at $\eta=\zeta=T=0$. Since the six rows belong to the invertible coordinate Jacobian $J_c$, their $6\times6$ block in $(\eta,\zeta,T)$ is nonsingular. The implicit function theorem gives local uniqueness. The angular zeros fix the three knot normals. The price at $-C$ is one, so the omitted row vanishes too. In the $(E,U)$ frame the last corner has equal prices under $N_0,N_1$, hence is $s_0 C$ with $s_0>0$. Its $N_9$ support line is $x-y/\Gamma=1$, giving $s_0(\Gamma A-\xi)=\Gamma$. The first normal supports at $U$ and passes through $s_0C$. Its intersection with the $N_5$ line is the endpoint corner $p(1,s_0)$ of \cite[\S2]{arc}. Its two equal prices under $N_2,N_3$ make it collinear with $J$; clearing the positive corner denominator gives the second equation of \eqref{arc} with $Z=1+s_0$. The other corner is $-p(s_0,1)$. The centered and budget equalities give $W_d=W_a$ and the prescribed actual gap along the arc. Conversely the regular equal-budget arc satisfies these retained equations. Its coordinate $t$ is a local parameter by invertibility and regularity. Thus $\partial_t\widehat f(0,t_X)=0$ exactly by split-branch stationarity. Here the zero-slack identification is needed only as a germ at the center.

\begin{proof}[Proof of Theorem~\ref{thm}]
In target coordinates each retained slack derivative of $\widehat f$ is less than $-0.96$. Integrate first in the slacks at fixed $t$. On the zero-slack slice integrate the curvature estimate \eqref{cert} from $t_X$, using exact stationarity. Substituting $\widehat f=f+zc_{14}$ gives for every feasible lift in the inner cube
\[
 f(Y_X)-f(Y)\ \ge\ 0.96\sum_{i\ne14}c_i(Y)
 +15000c_{14}(Y)+150000(t-t_X)^2 .
\]
Lemma~\ref{entry} supplies such a lift for each sufficiently nearby feasible body. Since $d(K,B)-1\le f(Y)$ and $d(X,B)-1=f(Y_X)$, this proves the comparison. Equality forces all slacks to vanish and $t=t_X$. Injectivity of the coordinate map then fixes $Y=Y_X$ and hence the body up to $\GL$. Conversely the two distance and index functionals are invariant under linear changes of representative.
\end{proof}

\section{Scope and assurance}
\paragraph{Scope and further directions.} The two neighborhoods are existential in Banach--Mazur distance. The explicit $5\cdot10^{-29}$ concerns the variables of the certificate. More distant off-arc competitors at the same levels remain open.
\paragraph{Research standard, status and verification.} The author's own AI Assisted Mathematical Research Public Release Standard (AIM-R), version 2.6, editorial edition 2, and its readability companion govern this provisional manuscript \cite{standard,guide}. The verification report identifies the finite checks and their mathematical dependencies.
\paragraph{AI assistance and actual human assessment.} The author directed the investigation. ChatGPT developed the candidate proof and certificates, Claude reviewed them, and Codex prepared the manuscript. The extent of the author's technical examination is undocumented.
\paragraph{Tools and supporting material.} The support ZIP contains the source, the replay and the Verification and Reproducibility Report at \path{report/verification.pdf}.
\paragraph{Reuse and corrections.} Original material is offered under CC0 1.0. Third-party material retains its own terms. Corrections: \url{https://tally.so/r/XxVr7O}.

\end{document}